\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[textwidth=6in,textheight=8.45in,centering]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{sea}{RGB}{12,74,92}
\usepackage[colorlinks=true,allcolors=sea,bookmarksnumbered=true,pdfauthor={David Ganz},pdfsubject={ORCID 0009-0007-5800-6981},pdftitle={Finite cancellation for polynomial-time cardinality}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\U}{\{0,1\}^{*}}
\newcommand{\eqp}{\simeq_{\mathrm p}}
\newcommand{\eps}{\varepsilon}

\title{\color{sea}\bfseries Finite cancellation for polynomial-time cardinality}
\author{David Ganz\\{\small\href{https://orcid.org/0009-0007-5800-6981}{ORCID 0009-0007-5800-6981}}}\date{}
\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
For every fixed integer $d\ge 2$, cancellation of $d$ from polynomial-time
bijections with polynomial-time inverses on arbitrary languages is equivalent
to $\PP=\PS$. The same equivalence holds on languages decidable in
time $2^{O(N^\eps)}$ for any fixed $\eps>0$. Under separation we construct
countably many pairs for each $d$ whose only additive relations are generated
by equality of $d$ copies within each pair. The upper bound pairs vertices
across consecutive length intervals in a regular bipartite graph. The lower
bound encodes a polynomial-space computation by three possible partitions of
the ends of an infinite graph. A finite count at the ends rules out every
unwanted bijection. We also show that under the collapse there is a decidable
many-one degree above which polynomial-time cardinality determines
polynomial-time isomorphism.
\end{abstract}
{\small\linespread{1.02}\selectfont\tableofcontents}\clearpage

\section{The cancellation problem}
Let $U=\U$. A language is any subset of $U$. Write $A\eqp B$ if
there are mutually inverse bijections between $A$ and $B$ computable in
polynomial time on their respective domains. We can always run the programs
with polynomial clocks and a fixed default on timeout. No behaviour is
prescribed off the domains. In particular a program implementing a bijection
need not decide either language. This is Grochow's p-equipollence
\cite[Definition 4.1]{G}. Write $[A]$ for the class of $A$, use disjoint
union with distinct finite tags for addition and write $dA$ for $d$
tagged copies. The choice of fixed tags has no effect on the class.
The same conventions apply to any fixed finite alphabet by encoding its
letters in fixed-size blocks.

For ordinary sets finite division holds without the axiom of choice.
For division by three see Doyle and Conway \cite{DC}, and for general
finite factors see Doyle and Qiu \cite{DQ}. Here an input is a word, and
one must compute its partner within a time bound depending on the
length of that word. A set-theoretic pairing alone gives no control
of this cost.

Nerode and Remmel studied polynomial-time equivalence types
\cite{NR}. Grochow \cite[discussion preceding Question 4.38]{G} explains
the role of the unary hypothesis in their finite cancellation theorem.
In length-lexicographic order a unary string has only linearly many
predecessors, whereas a binary word can have exponentially many. Grochow's
Question 4.38 asks whether $dA\eqp dB$ implies $A\eqp B$ for arbitrary
languages and every nonzero finite $d$. We treat the factors individually.

For integer $N\ge 1$ let $\ell(N)$ be the least $k$ with $N\le T_k$,
where $T_0=2$ and $T_{k+1}=2^{T_k}$. For each fixed real $\eps>0$
let $\mathcal D_\eps$ consist of languages decidable on inputs of length
$N$ by a deterministic machine simultaneously using time $2^{O(N^\eps)}$
and space $(N+2)^{O(1+\ell(N+2))}$.

\begin{theorem}\label{main}
Fix $d\ge 2$ and $\eps>0$. The following statements are equivalent.
\begin{enumerate}
\item $\PP=\PS$.
\item For all languages $A,B$, if $dA\eqp dB$ then $A\eqp B$.
\item The same implication holds for all $A,B\in\mathcal D_\eps$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{family}
Let $I=\{(d,i): d\ge 2,\ i\ge 1\}$, with $d_t=d$ for $t=(d,i)$.
For every $\eps>0$ there are languages $A_t,B_t\in\mathcal D_\eps$ for
$t\in I$ satisfying $d_t A_t\eqp d_t B_t$. If $\PP\ne\PS$, then for all
finitely supported vectors of nonnegative integers, the sums
\[
 X(a,b)=\sum_{t\in I}\big(a_t[A_t]+b_t[B_t]\big)
\]
satisfy $X(a,b)=X(a',b')$ exactly when, for every $t$,
\begin{equation}\label{law}
 a_t+b_t=a'_t+b'_t,\qquad a_t\equiv a'_t\pmod{d_t}.
\end{equation}
\end{theorem}

For instance, under separation, equality of $m$ copies at coordinate
$(6,1)$ holds precisely for $6\mid m$. Adding identical summands from any
of the displayed generators on both sides preserves every inequality
between these sums. The construction itself uses no separation oracle.
Once Theorem~\ref{family} is proved, taking one copy on opposite sides of a
single coordinate gives the implication from (3) to (1) in
Theorem~\ref{main}. The implication from (2) to (3) is immediate.

The main difficulty is that a proposed bijection need not respect any graph
used to define the languages. We first count what would have to happen if it
respected individual components. A selection of whole components then turns
a failure of that local test into a permanent failure on the chosen languages.
Section~\ref{split} treats a separate question about extending bijections to
permutations of $U$.

\section{Cancellation in polynomial space}
Suppose $dA\eqp dB$. Form a bipartite multigraph with a left and a right
copy of $U$. Each vertex has $d$ numbered ports. Join a left port to a
right port exactly when the two clocked programs on the corresponding
tagged inputs return one another. Thus each port has at most one incident
edge. On the designated vertices (left $A$ and right $B$) all ports are
occupied and every neighbour is designated. By reciprocity there are no
edges from outsiders into this subgraph. The construction below uses only
the programs.

Give a vertex with word $x$ size $2+|x|$. Choose an integer $c\ge 2$ so
that every neighbour has size at most the $c$th power of the vertex size,
using both clocks. Set $t_0=2$ and $t_{j+1}=t_j^c$. Let $G_j$ be the
induced graph up to size $t_j$. The new vertices at step $j$ are the ones
absent from $G_{j-1}$, with $G_{-1}$ empty.

\begin{lemma}\label{pair}
There is a pairing of all designated left vertices with all designated
right vertices, computable in either direction in polynomial space, with
partner size at most the input size to the power $c^2$.
\end{lemma}
\begin{proof}
Use the order by length and then lexicographically on each side. At step
$j$ in each designated connected component of $G_j$, leave unpaired
exactly the absolute side imbalance, as a suffix of the new vertices of the
larger side. Pairs need only lie in a common component.

To implement this invariant, consider an old component $H$ inside a
current component $K$. If $H$ has $e>0$ more left than right vertices,
at least $de$ left ports go outside $H$, since its right vertices account
for at most $d$ ports each. Every such edge ends at a new right vertex of
$K$ by the size bound and the definition of old components. Summing over
all left-heavy $H$ in $K$ and dividing by $d$ gives enough new right
vertices to absorb all old unpaired left vertices. The same argument
applies with the sides exchanged.

Pair the old unpaired vertices of each side in order with an initial segment
of the opposite new list. Pair the two remaining new lists in order until
one is exhausted. This proves the suffix invariant, including the first step
when the old lists are empty. Every vertex is therefore paired at its own
step or the next. If its first step is $j$, then $t_{j+1}$ is at most its
size to the power $c^2$.

For computation, membership in the unpaired list at a cutoff is a test
of newness, side imbalance and rank among the new vertices of that side
in the component. All three are obtained by enumeration and connectivity
tests. In particular one can enumerate the old unpaired vertices in a
current component by applying this test at the preceding cutoff, without
reconstructing any earlier pairs. Counts and ranks now implement the two
pairing operations in either direction. If still unpaired, apply the same
rule at the next step.

Connectivity up to size $t$ takes polynomial space in $t$ by the path
halving argument of Savitch \cite{S}. There are at most $2^{t+1}$ vertices.
Test for paths of length at most $2^k$ by enumerating all possible middle
vertices and testing the two halves successively for $k-1$, starting with
$k=t+1$ and using equality or adjacency at depth zero. Each stack frame
uses polynomial space. Enumeration counters have $O(t)$ bits and only a
bounded number of enumeration routines are nested outside this recursion.
On inconsistent counts or absent partners return a default. All these
bounds hold on arbitrary inputs.
\end{proof}

Under $\PP=\PS$, the length and individual bits of the output of each
routine can be computed in polynomial time. Indeed the decision tests for
the output length and for any specified bit are in $\PS$, and the output
length is polynomially bounded. This proves (1) implies (2) in
Theorem~\ref{main}.

\section{A three-valued function}
The following lemma uses the idea of eliminating candidates by membership
comparisons \cite{O}. We give the reduction because our graph will use
exactly three possible answers.
\begin{lemma}\label{avoid}
There is a total polynomial-space function $h:U\to\{0,1,2\}$ such that
if a polynomial-time function with the same codomain disagrees with $h$
on all but finitely many inputs, then $\PP=\PS$.
\end{lemma}
\begin{proof}
Fix a polynomial-space decider for a $\PS$-complete language. For example,
use acceptance by a deterministic machine on a given input within a unary
work space bound. A universal simulator rejects on overflow or after the
number of bounded configurations is exceeded, using a polynomial-bit
counter. Every polynomial-space decider reduces to this problem by appending
its own code and a unary polynomial bound.

For input $x$ let $C_x(u)$ be the configuration after $u$ steps, with
halting configurations stationary and all configurations padded to length
$p(|x|)$ for a fixed polynomial $p$. On a query consisting of $x$, binary
times $u,v$ and three distinct equal-length binary strings indexed by
$0,1,2$, return the index of the prefix of $C_x(u)C_x(v)$ among them, or
zero if absent. Return zero on malformed queries. Direct simulation with a
binary counter uses polynomial space.

Hardwire any finite exceptions to obtain an everywhere disagreeing routine.
To find $C_x(r)$ given $C_x(l)$ and $l<r$, handle one step directly.
Otherwise set $m=\lfloor(l+r)/2\rfloor$. Starting with the empty prefix
of $C_x(m)C_x(r)$, extend the candidates by one bit in all possible ways.
Whenever three or more candidates remain, query the routine on any three
at times $m,r$ and remove the indicated one. The true prefix survives
even when outside the queried triple. After $2p(|x|)$ extensions there are
at most two complete pairs and one is true. With a single pair return its
endpoint. If the two midpoints differ, solve recursively on $[l,m]$ and
take the endpoint paired with the true midpoint. If they agree, solve on
$[m,r]$ from their common midpoint. Only one recursive call is made, with
interval length at most $\lceil(r-l)/2\rceil$. Starting at time zero with
$r=2^{p(|x|)}$ gives polynomial depth and polynomial work per level.
The configuration at that time decides the complete language.
\end{proof}

\section{A graph with three possible partitions}
Fix $d\ge2$ and $z\in U$, and write $n=|z|+1$. All arm indices are
in $\mathbb Z/d\mathbb Z$. There are $d$ left centres $r$, each with
$d$ arms. An arm consists of a finite sequence of pairs followed by
infinitely many more pairs called its tail. Each pair consists of a right
and a left vertex with $d-1$ parallel edges between them. Connect the
centre to the first right vertex and each paired left vertex to the
following right vertex by single edges. Use ports $1,\ldots,d-1$ in order
on the parallel edges and port $d$ for each single edge at a paired
vertex. At a centre use the initial arm index in a fixed order for the
port. Each vertex now has degree $d$.

Call the centres and finite pairs the interior. Each component has one
more left than right interior vertex. Tail names specify $z$, a label
$(i,j)$, a positive unary position and a side. The centre belonging to
a tail is $\pi_{h(z)}(i,j)$, where
\begin{equation}\label{parts}
 \pi_0(i,j)=i,\qquad \pi_1(i,j)=j,\qquad
 \pi_2(i,j)=i+\mathbf 1_{\{j=0\}}.
\end{equation}
In particular a tail name can be written without computing $h$.

\begin{lemma}\label{local}
The interior pairs admit names of length polynomial in $n$ for fixed $d$
such that following a port and returning its reciprocal port takes
polynomial time on all actual vertices. For some fixed integer $q\ge1$
the interior can be enumerated with component labels in time
$2^{O(n^q)}$ and polynomial space for fixed $d$. The actual component of
a claimed vertex, or its invalidity, can be determined within the same
bounds plus polynomial time and space in the name length.
\end{lemma}
\begin{proof}
Use a deterministic machine for $h$ with fixed polynomial configuration
length and a time bound $2^k$ for polynomial $k=k(n)$, obtained by
counting configurations. Halted configurations are stationary. Extend the
one-step successor $F$ to all register patterns by a default. Following
Bennett's reversible simulation method \cite{B} (see also \cite{BTV} for the general time--space tradeoff), implement
\[
 (X,Y)\longmapsto (X,Y\mathbin{\oplus}F^{2^k}(X))
\]
with scratch registers initially and finally zero, where $\oplus$ is
bitwise exclusive-or. At depth zero this is a single reversible instruction.
At depth $k>0$ compute the depth $k-1$ result from $X$ into a fresh zero
register $Z$, use $Z$ as source for the depth $k-1$ operation on $Y$, and
reverse the first subroutine. Scratch below this level can be reused. The
result follows by induction with $k$ extra registers and $3^k$ instructions.
A binary instruction index determines its operation in polynomial time by
descending the three equal blocks, keeping register labels and direction.
In a reversed block use the reflected index and inverse operation.

Start with the machine's initial configuration on $z$, zero destination
and scratch, and two arm registers $(r,j)$ for arm $j$ of centre $r$.
Run the reversible sequence, apply the permutation in the corresponding
column of the following table, and undo the sequence.
\[
\begin{array}{c|ccc}
 \text{answer}&0&1&2\\ \hline
 \text{final arm registers}&(r,j)&(j,r)&(r-\mathbf1_{\{j=0\}},j)
\end{array}
\]
The control register is unchanged by the permutation. All non-arm
registers therefore finish at their known initial values. The output
labels have exactly the inverse grouping \eqref{parts}.

Include a pair at every prefix of this full sequence, including both
endpoints. Its name contains $z$, the binary prefix index, the current
register vector and the side. No separate initial arm label is stored.
Keep only actual runs. At equal indices the different initial arms have
distinct states by reversibility. One forward or inverse instruction
gives the neighbouring pair, and the known endpoint registers allow both
attachments without simulating the run. The graph may be inspected
globally by looping over the initial arms and generating one state at a
time. A proposed interior name can be compared during this enumeration,
and a tail can be assigned using $h(z)$ directly. The exponential factor
comes from the fixed machine and the depth $k(n)$, independent of $d$.
\end{proof}

\section{Testing proposed bijections}
Use a canonical encoding of finite sums. Each copy tag specifies a
coordinate, a choice of $A$ or $B$, and a copy number. On each side of a
proposed equality these tags must be in the corresponding coefficient
ranges. At coordinate $t$ the $A$ words will be left vertices and the $B$
words right vertices. Additional fixed identifying fields and a padding
block of length $n^L$ for a fixed positive integer $L$ may be included in
every vertex name in this section. They are required to agree within one
graph.

Fix vectors violating \eqref{law}, an offending coordinate $t$ and a pair
of clocked polynomial-time programs $f,g$ proposed as the forward and
backward maps. Suppress $t$ on the coefficients and put $d=d_t$.
In each component consider all source and target copies prescribed at
$t$. A test on a source copy $v$ requires $f(v)$ to be an allowed target
copy of an actual vertex in that component and $g(f(v))=v$. Test a
target copy by interchanging the roles. These requirements concern a
single component in isolation.

If $a+b\ne a'+b'$, use instead a graph of just one left and one right
vertex joined by $d$ parallel edges with matching port numbers. Test all
copies. The different finite cardinalities force a failure for every $z$.

Otherwise set $s=a-a'$, so $b-b'=-s$ and $d\nmid s$. Use the graph of
Section~4. Choose an explicit polynomial bound $b_0(n)$ on the output
length of either program on any tagged interior input from its side,
using the clocks and the bounds on name lengths. Test all copies of all
interior vertices and all copies through position $b_0(n)$ of every tail
in both directions. Every valid tail image of an interior input falls in
this range by the unary position encoding.

\begin{lemma}\label{failure}
If $\PP\ne\PS$, then for infinitely many lengths $|z|$ some $z$ of
that length admits a failed test.
\end{lemma}
\begin{proof}
Only the equal-total case needs proof. On each tail $(i,j)$ through
the cutoff compute the integer
\[
 \begin{aligned}
 F_{ij}&=\#\{\text{target copies sent by }g\text{ to the interior}\}
       \\ &\quad -\#\{\text{source copies sent by }f\text{ to the interior}\}.
 \end{aligned}
\]
For this computation use only syntax, checking for an interior format
with the prescribed fields, side and allowed opposite tag. Count malformed
answers as zero. This array is computable in polynomial time in $n$ by
generating tail inputs alone, including the padding.

Suppose every test passes for this $z$. All counted images are now actual
vertices in the same component as their preimages. Within a component,
each source interior copy going to a tail contributes one to the first
count through its inverse, and each target interior copy coming from a
tail contributes one to the second. Reciprocity and the cutoff ensure
these correspondences are exact. Interior-to-interior pairs consume
equal numbers on both sides. Consequently, if the component has $u+1$
left and $u$ right interior vertices, then
\[
 \sum_{\pi_{h(z)}(i,j)=r}F_{ij}
 =(a-a')(u+1)+(b-b')u=s
\]
for its centre $r$.

No integer array can give $s$ on every fibre of all three partitions.
The equations for $\pi_0$ and $\pi_2$ at $r$ imply
$F_{r,0}=F_{r-1,0}$. The $\pi_1$ equation at zero then gives
$s=dF_{0,0}$, a contradiction. Return the first partition having a
failed equation. This polynomial-time function differs from $h(z)$
whenever all tests pass. If only finitely many lengths admitted a
failure, Lemma~\ref{avoid} would give $\PP=\PS$.
\end{proof}

\section{Effective selection of components}
Enumerate tasks consisting of four finite coefficient lists violating
\eqref{law} and two polynomially clocked programs. Use explicit clocks
with integer parameters, so that all polynomial-time routines on their
designated domains are covered. Use a computable ordering of coordinates
and choose the first violation in each task.

A layer with parameter $n\ge1$ uses inputs $z$ of length $n-1$. Include
in every vertex name the coordinate, task index, graph type, $z$ and a
block of $n^L$ zeros in addition to the vertex data. Use canonical,
self-delimiting fields, for instance binary strings with unary length
prefixes, and canonical binary integers except for the unary tail
position. The layer is determined by the literal $z$ field. In particular
a claimed layer can be read in polynomial time in the reply length.
The task index is an inert field for port computations. The programs in
Lemma~\ref{failure} act on these very names, with their actual copy tags.
The task, coordinate, graph type and $L$ are fixed in that lemma.

At most one whole component will be retained per layer. The left and
right names retained at coordinate $t$ define $A_t$ and $B_t$.
Independently of how the selections are made, the port maps give
$d_t A_t\eqp d_t B_t$, since retaining a component preserves every edge
at its vertices. The port maps copy the identifying fields without
decoding a task or testing a selection. Thus \eqref{law} suffices for
equality by replacing groups of $d_t$ summands and permuting tags.

\subsection{Permanent decisions}
Process layers in increasing order. A layer reserved for exclusion is
empty. At every other layer take the first unfinished task and search
all $z$ of that length for a failed test, generating actual component
labels by Lemma~\ref{local}. Fix deterministic search orders. If none
is found or the bounded computation below times out, leave the layer
empty and keep the task. Otherwise let $v$ be a failing tested copy in
component $C$ and let $w$ be the reply. Treat either direction as the
forward direction for this decision.
\begin{enumerate}
\item If the round trip fails, retain $C$. Whether $w$ is excluded or
included, this defeats the programs. The same choice works for invalid
syntax or an inadmissible opposite tag.
\item For a correct round trip with admissible syntax and tag, if $w$
points to the current layer, retain $C$ alone. It cannot be an admissible
opposite copy in $C$, by failure of the test.
\item If instead $w$ points to a later layer, reserve that layer for
exclusion and retain $C$.
\item If $w$ points to an earlier layer, check its already determined
membership in the opposite sum. If absent, retain $C$. If present, leave
the current layer empty. In this last case the reverse program sends
the included $w$ to the excluded $v$.
\end{enumerate}
In each completed decision mark the task finished. Tentative decisions
discarded on timeout make no changes, including to reservations. Every
completed task has a permanent witness and reserves at most one layer.

\subsection{Time and space}
We specify the resource bounds because the degrees of the program clocks
are unbounded across tasks. For a fixed task, fixed $L$ and a fixed finite
history of nonempty layers and reservations, a layer search and decision
can be run in time $2^{O(n^q)}$ times a polynomial in $n$ and in polynomial
space in $n$, enlarging the fixed $q$ of Lemma~\ref{local} if necessary.
Indeed we loop successively over $z$, arms, program prefixes and test
copies. Component verification may repeat the enumeration inside a test,
with a fixed nesting depth. No list of exponential size need be stored.
The tail cutoff, calls to both clocked programs including round trips,
and parsing of their replies have polynomial cost for a fixed task.
Compare identifiers before checking actual component membership. Only a
match with the current graph or an earlier retained record requires a
graph computation, always with parameter at most $n$. In particular no
simulation of $h$ on a longer claimed input is required. None of the
exponential loops depends on $L$.

Run a fixed interpreter with a step budget and a work space budget at
layer $n$ given respectively by
\[
 H_n=2^{n^{q+1}},\qquad W_n=(n+2)^{q+2+\ell(n+2)}.
\]
Charge the tentative computation, including task decoding, all program
simulations and proposed record updates, to these budgets. Abort if either
is exceeded. The supervisor can maintain a counter of $n^{q+1}+1$ bits,
track occupied cells and compute $\ell$ by capping tower values at $n+2$.
Keep the number of finished tasks, a list of reservations and one short
description per retained component (identifiers and centre). The current
layer number supplies the default empty history. With sequential lists,
maintenance and simulation through layer $n$ cost at most a polynomial
in $nH_n$ time and a polynomial in $nW_n$ space. In particular records
can be stored by copying at most $W_j$ work symbols from a successful
step $j$. The clock measures steps of the interpreter, with bookkeeping
overhead allowed outside that clock.

Under separation a permanently unfinished first task would leave a fixed
finite history and only finitely many reserved layers. Both budgets
eventually suffice for its entire computation because $\ell(n)$ tends
to infinity. Lemma~\ref{failure} then forces completion. Induction gives
completion of every task, proving necessity of \eqref{law}.

Finally choose an integer $L$ with $L\eps>q+1$. On an input of length
$N$, check the format and padding first. If valid, reproduce decisions
only through its layer $n\le N^{1/L}$. Compare the identifying fields with
the selected record before checking the actual vertex and component.
This last check takes polynomial space in $N$ and time polynomial in $N$
times $2^{O(n^q)}$ for each fixed coordinate. The bounds on $H_n$ and
$W_n$ give membership in $\mathcal D_\eps$, whether or not the classes
separate. This completes Theorems~\ref{family} and~\ref{main}.

\section{A decidable base for the isomorphism question}\label{split}
A p-isomorphism of $B$ with $B'$ is a permutation of $U$ taking $B$
onto $B'$ with both directions computable in polynomial time.
Write $S\le_m^{\mathrm p}B$ if a total polynomial-time function $r$
satisfies $x\in S$ exactly when $r(x)\in B$.

\begin{theorem}\label{cone}
If $\PP=\PS$, then for every $\eps>0$ there is $S\in\mathcal D_\eps$
such that whenever $S\le_m^{\mathrm p} B$ and $B\eqp B'$, the languages
$B,B'$ are p-isomorphic.
\end{theorem}

A \emph{copy} of $U$ means a set $R\eqp U$.
Every copy is in $\PP$ by testing whether the inverse followed by the
forward map returns its input, using clocked total extensions.

\begin{lemma}\label{inj}
Under $\PP=\PS$ the range of any total polynomial-time injection
$f:U\to U$ contains a copy of $U$.
\end{lemma}
\begin{proof}
For each $n\ge0$ take the outputs on inputs of length $n+2$ whose
output length is at least $n+1$. At most $2^{n+1}-1$ outputs are lost.
Map the words of length $n$ in order to the first $2^n$ remaining
outputs in length-lexicographic order. The lists for different $n$ are
disjoint by injectivity. Ranking and selection use polynomial space by
enumerating inputs and recomputing outputs for comparisons. Inversion
need only try $n$ below the given output length. Both output bounds are
polynomial, so the bit and length argument after Lemma~\ref{pair} applies.
\end{proof}

\begin{lemma}\label{copy}
Any $D\in\PP$ containing a copy of $U$ is itself a copy.
\end{lemma}
\begin{proof}
We include the length-increasing Cantor--Bernstein argument
\cite{BH,G}. Let $j:U\to D$ map onto the given copy and let $p$ be a
nondecreasing integer polynomial upper bound on inverse output length. Replace
$j(x)$ by $j(1^{|x|}0x0^{p(|x|)+1})$. This injective map strictly
increases length by the inverse bound. Its inverse on the image uses
the original inverse and decodes the padding. Embed $D$ into $U$ by
prefixing a zero. The images are in $\PP$ by round-trip tests and
membership in $D$. In the disjoint union each vertex has one successor
and at most one predecessor under these alternating injections. Follow
predecessors to the start of the ray, then pair successive vertices
starting with the first two. The number of backward steps is bounded
by input length. Their parity determines whether to use the predecessor
or successor, so both partner maps run in polynomial time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cone}]
Enumerate triples $(r_e,g_e,h_e)$ of total clocked polynomial-time
programs by binary descriptions indexed by positive integers $e$,
using a default triple for invalid codes. Use unary clock degrees in
the descriptions and clocks of the form $(m+2)^k$ on inputs of length
$m$, allowing arbitrary positive $k$. The code can be parsed in time
polynomial in $e+2$. For some fixed integer $a\ge1$ the evaluation of
the three programs in succession on inputs of length at most $N$ costs
at most $(N+2)^{(e+2)^a}$ steps when $N\ge e$. This follows by composing
the three polynomial clocks of degree at most $e+2$ and using, for
example, a tape simulation that scans the entire description and current
tapes at every step. Increase $a$ to absorb its polynomial overhead.

Choose a positive integer $K$ with $1/K<\eps$. For each $e$ use the
disjoint image of the map
\[
 P_e(x)=1^e0\,0^{T_{(e+2)^a}}\,1\,1^{|x|}0\,x\,0^{(|x|+1)^K},
 \qquad x\in U .
\]
For fixed $e$ this map and its inverse on the image are polynomial-time
computable, since the tower length is a constant. Uniform recognition
on inputs of length $N$ uses capped tower evaluation up to $N+1$,
rejecting as soon as the required length exceeds $N$.

Order the words in each image by length and then lexicographically. Call a
word $v$ in this image bad if
\[
 h_e(g_e(r_e(v)))\ne r_e(v)
 \quad\text{or}\quad
 r_e(u)=r_e(v)\ \text{for some earlier word }u\text{ in the same image}.
\]
Include in $S$ exactly the first bad word of each image having one.
This definition is decidable. To test $v$, inspect it and all predecessors
in its image, checking collisions only against still earlier words. The
use of the later member of a collision is essential to this finite search.
At length at most $N$ the candidates arise from words $x$ of length at
most $N^{1/K}$. Even enumeration of all pairs costs $2^{O(N^{1/K})}$
iterations with polynomial space for the indices. On a valid input
$(e+2)^a\le\ell(N+2)$, so the program simulations cost
$(N+2)^{O(1+\ell(N+2))}$ time and space per iteration. This time factor
is $2^{o(N^\eps)}$ since $\ell(N+2)=O(\log(N+2))$. Reusing memory
proves $S\in\mathcal D_\eps$.

Now take a reduction $r$ of $S$ to $B$ and witnesses $g,h$ for
$B\eqp B'$. Choose an index $e$ for their clocked extensions. The image
of $P_e$ contains no bad word. Indeed a first bad word belongs to $S$,
so its image under $r$ lies in $B$ and passes the round trip. Every
earlier word is outside $S$ and maps outside $B$, excluding a collision.
Hence $rP_e$ is an injection and its range lies in $D\setminus B$, where
\[
 D=\{y:h(g(y))=y\},\qquad E=\{y:g(h(y))=y\}.
\]
These are polynomial-time sets containing $B,B'$ respectively, and
$g,h$ are inverse bijections between them. By Lemma~\ref{inj} take a
copy $R\subseteq D\setminus B$. Its image $g(R)$ is a copy contained
in $E\setminus B'$. Keep $g$ on $D\setminus R$ and pair the complements
\[
 (U\setminus D)\cup R\qquad\text{and}\qquad
 (U\setminus E)\cup g(R)
\]
by Lemma~\ref{copy}. Both complements are polynomial-time sets, and both
are disjoint from their respective designated languages. This gives the
required permutation with polynomial-time inverse.
\end{proof}

\begin{corollary}
Grochow's Conjecture 4.9 \cite{G} implies $\PP\ne\PS$ and hence the
exact addition law of Theorem~\ref{family}. The implication already
holds if for every $S\in\mathcal D_\eps$, for one fixed $\eps>0$,
some $B$ above $S$ has two distinct p-isomorphism classes within $[B]$.
\end{corollary}
\begin{proof}
The conjecture asks for infinitely many such classes above each base
language. Under the collapse, Theorem~\ref{cone} supplies a base for
which every such cardinality contains only one class.
\end{proof}

The equivalences leave the unconditional truth of finite cancellation
dependent on the complexity class question. In particular the decision
bounds for the witnesses do not place them in $\PP$.

\end{document}